\documentclass[11pt]{article}
\pdftrailerid{}
\usepackage[letterpaper,margin=0.85in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,graphicx}
\usepackage{txfonts}
\usepackage{microtype,xcolor,tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={A quadratic bound for simultaneous basis replication on regular bipartite multigraphs},pdfauthor={Mark Gladden - Astra 6.3}}
\definecolor{ink}{HTML}{1E4968}
\definecolor{aqua}{HTML}{007568}
\definecolor{rust}{HTML}{A24414}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}
\newtheorem{proposition}[lemma]{Proposition}

\theoremstyle{definition}
\newtheorem{example}[lemma]{Example}
\newcommand{\Z}{\mathbb Z}
\newcommand{\NN}{\mathbb Z_{\ge 0}}
\newcommand{\1}{\mathbf 1}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\links}{\mathcal R}
\newcommand{\direct}{\mathcal D}
\title{A quadratic bound for simultaneous basis replication\\on regular bipartite multigraphs}
\author{Mark Gladden - Astra 6.3\\\small\href{https://eqp.ai}{EQP.ai} research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Each edge of a $d$-regular bipartite multigraph carries $d$ positions forming a basis in the matroid at each end. Can we select $t$ positions with repetition on every edge so that each vertex can partition its selections into $t$ bases? If $p$ is the gcd of the feasible orders, we prove that every multiple of $p$ at least $20d^2$ is feasible, independently of the size of the graph. We compute $p$ from a finite abelian quotient of order dividing $d$ on each connected component. The key estimate routes prescribed endpoints with zero total signed weight through a system of permutations, with a bound on visits independent of the number of permutations. In a square of bases of a single graphic matroid, at most four distinct cell bases suffice to realize any nonzero additive submonoid of the nonnegative integers as the feasible orders, allowing the rank to vary. Even at period one, the quadratic order of the bound is sharp.
\end{abstract}

\section{The replication problem}\label{sec:intro}

The matroid form of Kahn's question asks whether every $n\times n$ array of bases of a rank-$n$ matroid admits a selection of one element per cell making each row and each column a basis. Harvey \cite[Conjecture~3 and Theorems~4 and~8]{Harvey} disproved this for every even $n\ge4$ using four spanning trees of a wheel. What happens if we allow $t$ selections per cell and ask that each line split into $t$ bases? Taking every element of every cell once works at $t=n$. The question is which other orders work, and how long failures can persist.

We allow varying matroids and an arbitrary pattern of incidences. Let $\Gamma=(X,Y;E)$ be a finite nonempty $d$-regular bipartite multigraph, $d\ge1$. Each edge $e$ carries a set $B_e$ of $d$ labelled positions. These sets are disjoint. Each vertex $v$ carries a matroid $M_v$ of rank $d$ on $P_v=\bigcup_{e\ni v} B_e$, with each incident $B_e$ a basis. The matroids at the two ends of an edge may differ.

A \emph{replication of order $t$}, for $t\in\NN$, assigns a nonnegative integer $x_z$ to every position $z$, with
\begin{equation}\label{eq:goal}
 x(B_e)=t\quad(e\in E),\qquad
 \text{the multiset on $P_v$ splits into $t$ bases of $M_v$}\quad(v\in X\cup Y).
\end{equation}
Here $x(U)=\sum_{z\in U}x_z$. Both ends use the same multiplicities. They choose their partitions independently. A basis may use several positions from one edge, and the partitions need not give $t$ simultaneous selections of order one.

Write $S$ for the feasible orders and $p=\gcd S$ for the \emph{period}. Concatenation makes $S$ an additive monoid containing $0$ and $d$. Thus $p\mid d$, and the attained residues modulo $d$ form a subgroup. Adding $d$ repeatedly to a representative of each attained residue shows that eventually all multiples of $p$ occur. The issue is to bound the threshold using $d$ alone.

\begin{theorem}[Uniform threshold]\label{th:main}
For every such instance,
\[
 t\ge20d^2 \quad\Longrightarrow\quad \bigl(t\in S\ \Longleftrightarrow\ p\mid t\bigr).
\]
If $\Gamma$ is connected, the construction in Section~\ref{sec:group} gives a finite abelian group $H/K$ of order dividing $d$ and an element $\bar\sigma$ with $p=\ord(\bar\sigma)$. For a disconnected graph, $p$ is the least common multiple of the component periods.
\end{theorem}

Call the instance \emph{common} if the $M_v$ are restrictions of one matroid on the positions. Repeated occurrences of the same element can be represented by parallel positions. A \emph{square} will mean a common instance on $K_{n,n}$, with rows on the left and columns on the right. Counts of distinct cell bases refer to the underlying bases before labelling repeated occurrences.

\begin{theorem}[Maximal period]\label{th:max}
For connected $\Gamma$ and $d>1$, equality $p=d$ holds precisely under the following conditions. At each vertex the matroid is a partition matroid with $d$ parallel classes labelled by $\Z/d\Z$, one position per class on each incident edge. The labels can be chosen so that the correspondence across an edge $e$ from left to right is translation by $c_e$, with $c_e=0$ on a spanning tree and $\sum_e c_e$ generating $\Z/d\Z$. In particular, a connected common instance has $p<d$.
\end{theorem}

\begin{theorem}[Squares with four bases]\label{th:examples}
For each nonempty list of positive integers $a_1,\dots,a_s$, there exists a graphic square of rank $n=2\sum_i a_i$ with at most four distinct cell bases and
\[
 S=\langle a_1,\dots,a_s\rangle
   =\Bigl\{\sum_{i=1}^s b_i a_i : b_i\in\NN\Bigr\}.
\]
Thus all nonzero additive submonoids of $\NN$ occur. In particular, for $a\ge2$ there are period-one squares of rank $4a+2$ whose first positive order is $a$ and whose least threshold for all orders is $a(a-1)$.

At fixed rank $n>1$, every proper divisor $m$ of $n$ occurs with $S=m\NN$ in a square with at most four complex vector bases.
\end{theorem}

A common instance of prime degree therefore has all sufficiently large orders if connected. Theorem~\ref{th:examples} shows why the threshold matters even when there is no congruence obstruction. We do not determine the optimal constant or decide feasibility at small orders in general. Section~\ref{sec:pair} also realizes any prescribed finite abelian group and distinguished element in the construction of Theorem~\ref{th:main}.

\subsection{Comparison with related problems}

Buci\'c, Kwan, Pokrovskiy and Sudakov \cite[Theorem~1.2]{Bucic} obtained a partial one-copy selection with roughly half the rows forming bases and independent columns on those rows. In a square constant along each row, a stronger way to achieve \eqref{eq:goal} is to decompose $t$ labelled copies of the $n$ input bases into $nt$ rainbow bases, each using one element of each row. Group them into $n$ batches of $t$, one per column. Hernandez Juan \cite[Theorems~1.1 and~1.3]{Hernandez} proves eventual rainbow decomposition for vector configurations. Lin \cite[Theorems~1.1 and~1.2]{Lin} proves it for matroids at $t\ge2n^5$. Ercan \cite[Theorem~A]{Ercan} gives a threshold $\lceil n/2\rceil$ in characteristic zero, even with fresh bases sent bijectively to prescribed cyclic intervals. Our cell bases may vary independently in both directions. We impose no rainbow condition on the local partitions.

One can compute a qualitative period by a general lattice argument, as in Ercan \cite[Lemma~14.9]{Ercan} for prescribed completions. Introduce a variable for the multiplicity of each basis at each vertex. Equate the induced position counts to the shared variables $x_z$, impose the edge totals and require $t$ bases at each vertex. Keep only variables positive in some feasible solution. A sum of witnesses is positive throughout this support, so any signed integral solution there becomes nonnegative after adding enough copies of this sum. The signed orders are consequently $S-S=p\Z$. The size of this system depends on the whole graph. The proof below bounds the correction required at \emph{each} local component of the exchange graph, even when the total correction is large.

For partition matroids as in Theorem~\ref{th:max}, arbitrary permutations give the distortion-colouring model at order one, here with $d$ colours. Georgakopoulos \cite[Problem~1.2 and \S2]{Georg} considers a palette of $d+1$. Two vertices joined by the rows of a Latin square give an exact overlap with known integer-weight criteria. We identify the corresponding quotient in Section~\ref{sec:latin}. Our permutations need not form a Latin square, and general matroids add directed exchanges.

\subsection{Proof strategy}

A nearly uniform choice gives $t$ bases per vertex but can miss the edge totals. To correct them we link the two copies of each position and switch positions locally by basis exchanges. An Euler tour gets the totals right but may return to a different position. The group in Theorem~\ref{th:main} tests whether we can complete this walk to a circulation with the same edge totals, allowing additional closed walks in other components.

There are two quantitative difficulties. The correction may involve many independent edge labels. Section~\ref{sec:routing} bounds the visits needed for this task by two quantities that telescope as labels are added. Also, a long chain of exchanges need not itself be a legal exchange. Section~\ref{sec:rank} shows that a gain on any nearly tight set must visit one of a few local components. Together these facts let us verify all rank inequalities on the \emph{final} counts in Section~\ref{sec:lift}.

\section{Routing through permutations}\label{sec:routing}

Partition $n\ge1$ slots into nonempty blocks. Each letter of a finite alphabet acts by a permutation of the slots. Draw an arc for each slot and letter, from the block of the slot to that of its image. Retain loops and parallel arcs. A forward traversal contributes the letter's unit vector in the free abelian group on the alphabet, a reverse traversal its negative. Write $\wt$ for the resulting signed count vector. Travel within a block is free.

We prescribe a finite list of ordered pairs of blocks. A routing consists of a walk for each pair and any additional closed walks, possibly in other components. Count visits with multiplicity, including both endpoints of an open walk and counting a stationary path once. For a closed walk used as a circulation, count visits cyclically, once per departure.

\begin{lemma}[Endpoint routing]\label{lem:routing}
Suppose some routing has total weight zero, summed over all pairs and closed walks. If at most $m$ pairs lie in any one connected component, there is a routing of total weight zero with at most $m+5n$ visits to each block.
\end{lemma}

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,
 dot/.style={draw=ink,text=ink,circle,fill=white,minimum size=6mm,inner sep=0pt},
 leg/.style={->,line width=1pt,ink},
 plus/.style={->,line width=.9pt,aqua},
 minus/.style={->,line width=.9pt,rust,densely dashed}]
 \node[dot] (a) at (0,0) {$0$};
 \node[dot] (b) at (2.4,0) {$1$};
 \node[dot] (c) at (5.1,0) {$0$};
 \node[dot] (d) at (7.5,0) {$1$};
 \node[dot] (e) at (10.1,-.48) {$2$};
 \node[dot] (f) at (11.35,.65) {$3$};
 \node[dot] (g) at (12.6,-.48) {$4$};
 \draw[leg] (a)--node[above] {$+1$}(b);
 \draw[plus] (c) to[bend left=32] (d);
 \draw[plus] (d) to[bend left=32] (c);
 \draw[minus] (e)--(g);
 \draw[minus] (g)--(f);
 \draw[minus] (f)--(e);
 \node[font=\small] at (1.2,-1.2) {Prescribed path \quad $+1$};
 \node[font=\small] at (6.3,-1.2) {Forward cycle \quad $+2$};
 \node[font=\small] at (11.35,-1.2) {Reverse cycle \quad $-3$};
 \node at (3.75,0) {$+$};
 \node at (8.8,0) {$+$};
\end{tikzpicture}
\caption{A correction can require another component. For the single letter $(0\,1)(2\,3\,4)$ with singleton blocks, every walk from $0$ to $1$ has odd signed weight. A forward two-cycle and a reversed three-cycle bring the displayed total to zero.}\label{fig:route}
\end{figure}

\begin{proof}
Order the letters arbitrarily. For each prefix let $k$ count the current connected components and put
\begin{equation}\label{eq:H}
 H=\Z^{\{\text{current letters}\}}\big/
 \langle \wt(W): W\text{ a closed walk in any component}\rangle .
\end{equation}
Choose a root in each component and let $h(x)\in H$ be the weight of a path from its root to block $x$. This is well defined since we may reverse any walk. Feasibility means exactly that each pair $(s,t)$ lies within a component and $\sum(h(t)-h(s))=0$. Indeed, the remaining integral weight can then be cancelled by signed copies of closed walks. Figure~\ref{fig:route} illustrates the use of a single quotient across all components.

In any one component, give each slot its block's potential $h$. The multiset of potentials is invariant under translation by each letter, since that letter permutes the slots of the component. Thus $H$ is finite and every value occurs equally often. Its order $g$ divides the slot count in each component. In particular $kg\le n$.

\paragraph{Adding one letter.}
Adjoin $b$, and write $k',H',g'$ for the new data. Contract the old components to vertices and keep the $b$ arcs. Each vertex has equal indegree and outdegree by bijectivity, so every weak component is strongly connected. A forward $b$ arc from old block $x$ to old block $y$ receives the label
\[
 (h(x)-h(y),1)\in H\times\Z .
\]
A reverse traversal negates the label. Let $J$ be the subgroup generated by the label sums of signed closed walks in this contracted graph. Then
\[
 H'=(H\times\Z)/J .
\]
Indeed, quotient first by the old closed walks. A projected walk for a pair $(s,t)$ lifts by joining successive arcs inside the old components, with total weight in $H\times\Z$ equal to
\begin{equation}\label{eq:open}
 (h(t)-h(s),0)+\sum_{\text{projected traversals}}\text{signed label}.
\end{equation}
This follows by summing the differences of potentials between the entries and exits in each old component. The endpoint term disappears for a closed walk, and every projected closed walk lifts.

Let $r$ be the largest number of old vertices in one weak component. Thus $r\le 1+k-k'$. In each weak component take a simple forward cycle of length $\ell$, allowing a loop. Its label $(u,\ell)$ alone gives a quotient of size $g\ell$, since each coset has a unique representative with last coordinate in $[0,\ell-1]$. Consequently $g'$ is at most $g$ times the number of old vertices there. Summing over the weak components gives
\begin{equation}\label{eq:decrease}
 k'g'\le kg .
\end{equation}

\paragraph{Removing the letter while routing the pairs.}
Work backwards from a feasible list with at most $m$ pairs in any new component. Route each projected pair by a simple forward path or the reverse of a simple forward path, using an empty path at equal vertices. Choose the sign opposite to the running sum of last coordinates, in one list across all components. Each step has magnitude at most $r-1$, so the final sum has absolute value at most $r-1$. Each old vertex receives at most $m$ visits. Let $D$ be the sum in \eqref{eq:open} over these pairs. Feasibility gives $D\in J$.

Fix one simple forward cycle of length $L$ with label $c=(u,L)$. Then
\[
 q=|J/\langle c\rangle|=gL/g'.
\]
The signed fundamental cycles of a spanning forest generate $J$ by their labels. Indeed one can subtract the chord counts of any circulation along these cycles, leaving a circulation on a forest, which vanishes. This includes loops and parallel edges. Use a shortest path in the Cayley graph of $J/\langle c\rangle$ to represent $-D$ modulo $\langle c\rangle$ by at most $q-1$ such cycles or their reverses. Each visits any vertex at most once and contributes at most $r$ in absolute value to the last coordinate. The residual multiple of $c$ therefore needs at most $((r-1)+(q-1)r)/L$ copies of our fixed cycle or its reverse. The added visits per old vertex are at most
\begin{equation}\label{eq:cost}
 B=\frac{r-1}{L}+(q-1)\left(1+\frac rL\right).
\end{equation}

At each projected visit prescribe a pair consisting of the entry and exit blocks in the old component, including the given endpoints. A stationary path gives one pair too. The last coordinate is now zero and \eqref{eq:open} shows that the old pairs have total potential difference zero in $H$. We have a feasible old list with at most $m+B$ pairs \emph{per old component}. Any routing of it lifts to a routing for the enlarged prefix by inserting the chosen $b$ traversals. They simply join successive path ends, creating no new block visits. Extra old closed walks remain allowable.

\paragraph{Summing the costs.}
Write $\Delta=k-k'$ and $\Pi=kg-k'g'$. Both are nonnegative, and
\[
 (q-1)\frac rL
 =\left(\frac{g}{g'}-1\right)r+\left(1-\frac1L\right)r
 \le \Pi+(r-1)\le\Pi+\Delta .
\]
The first term is nonpositive for $g\le g'$ and otherwise is at most $k(g-g')\le\Pi$. Since $1\le L\le r$, \eqref{eq:cost} gives $B\le3\Delta+2\Pi$. The two sums telescope, each to at most $n$, since the empty prefix has $g=1$ and $k\le n$. At that prefix only stationary paths are needed. Reinstating all the letters proves the lemma.
\end{proof}

This also computes the quotient \eqref{eq:H} using finite groups of order at most $n$. At each step first reduce modulo $\langle c\rangle$, of index $gL\le gk\le n$, and then quotient by the fundamental-cycle labels. New potentials are obtained by following paths from new roots.

\section{How a local transfer affects rank}\label{sec:rank}

Fix a vertex, suppress its subscript, and write $r$ for matroid rank. For $x\in B_e$ put an \emph{ordinary exchange} $x\to y$ whenever $B_e-x+y$ is a basis, allowing $x=y$. Between an incident basis $B$ and any target basis $B'$ there is a perfect matching of ordinary exchanges from $B$ to $B'$. For each $y\in B'$ its neighbours in $B$ span it by its fundamental circuit, or by $y$ itself when $y\in B$. Independence of $B'$ gives Hall's condition. Between two incident bases we have matchings in both directions. Their union consists of directed alternating cycles, so each matched pair is in a single strongly connected component of the ordinary exchange graph.

Call these the \emph{local components}. Each $C$ contains the same number $d_C\ge1$ of positions of every incident basis. In particular there are at most $d$ local components. Order them by reachability, with $C\le D$ for a path from $C$ to $D$. For any down-set $I$, identified with its union of components,
\begin{equation}\label{eq:tight}
 r(I)=\sum_{C\subseteq I}d_C .
\end{equation}
Indeed, for any one incident basis the exchange neighbours of each $y\in I$ lie in $I$ and span $y$. Retain all internal arcs and all arcs along covers $C\lessdot D$ of this order. These suffice for reachability since each cover has an arc and every component is strongly connected.

For $U\subseteq P_v$ put
\begin{equation}\label{eq:delta}
 \delta(U)=d\,r(U)-|U|=\sum_{e\ni v}\bigl(r(U)-|U\cap B_e|\bigr).
\end{equation}
A component is \emph{mixed} if it meets both $U$ and its complement.

\begin{lemma}[Small deficit]\label{lem:rank}
If $\delta(U)<d$, at most $\delta(U)$ components are mixed, and no cover leads from a component disjoint from $U$ to one contained in $U$. Hence every path in the retained graph from outside $U$ to inside $U$ visits a mixed component.
\end{lemma}

\begin{proof}
Take a linear extension of the component order, with initial unions $\varnothing=I_0\subset I_1\subset\cdots\subset I_h=P_v$. Split $M_v$ into the direct sum of the minors $(M_v|I_j)/I_{j-1}$. A basis of this sum lifts to an original basis by successive extension along the chain. Conversely an original basis is a basis of the sum exactly when it saturates every $I_j$, equivalently when its count on every component is $d_C$ by \eqref{eq:tight}. Thus the sum is independent of the linear extension, and each $B_e$ is still a basis. This use of successive minors is related to the face decomposition in Lin \cite[\S4]{Lin}.

For the rank $r_*$ of the sum,
\[
 |U|\le d\,r_*(U)\le d\,r(U).
\]
The difference of the last two terms is divisible by $d$, so $r_*(U)=r(U)$ when $\delta(U)<d$. In each mixed component there is an internal arc entering $U$ from outside, by strong connectivity. Its exchange preserves all component counts and gains one on $U$ there. The corresponding source basis therefore has deficit at least one on that part of $U$ in the minor. Summing these nonnegative deficits over components and bases gives $d\,r_*(U)-|U|=\delta(U)$.

For a cover $C\lessdot D$, choose the extension with $C,D$ consecutive by listing the strict predecessors of $D$ other than $C$ first. They form a down-set by the cover property. Merge the steps for $C,D$ into one minor. All other minors stay unchanged. An exchange along the cover now preserves the coarser counts and exhibits rank at least $d_D+1$ on $D$ in the merged minor. If $U$ missed $C$ and contained $D$, the coarser sum would thus have rank on $U$ strictly above $r_*(U)=r(U)$, impossible by successive lifting. The path assertion follows by considering the first entry into $U$ if no mixed component is visited.
\end{proof}

\section{The group and the necessary congruence}\label{sec:group}

Assume $\Gamma$ connected. We use two graphs on at most $d$ vertices to record the obstruction. In the first, all moves are reversible. In the second, some additional exchanges are available in one direction only.

\subsection{Slots and blocks}

At each vertex number the positions in one incident basis by $d$ \emph{slots}, and transfer these names to every other incident basis by the matchings of Section~\ref{sec:rank}. Occurrences of the same slot at a vertex belong to one local component. Fix a spanning tree $T$ of $\Gamma$. Permute the names separately at each vertex so that the names of each position agree across every tree edge, working outwards from a root.

Make a local copy of each position at each end of its edge. At vertices in $X$ use the retained ordinary arcs. At vertices in $Y$ reverse them. Join the two copies of each position by a reversible \emph{link}, positive from $X$ to $Y$. With $F=E\setminus T$, give the positive links of edge $e\in F$ weight $\epsilon_e$ in $\Z^F$, its unit vector. All tree links and local arcs have weight zero. A reverse link has opposite weight.

Contract the local components, then take the strongly connected components of the zero-weight subgraph. Call the resulting vertices \emph{blocks}. All occurrences of any slot belong to a single block by tree travel and the local matchings. Thus the blocks partition the $d$ slots. The following property will let us lift walks through a block.
\begin{quote}
Any two specified local copies in a block can be joined in order by zero-weight moves visiting each local component at most once, where an entire internal passage counts as one visit.
\end{quote}
Indeed take a simple directed path in the graph of local components inside the block. The required arrival and departure positions within each component can be joined by strong connectivity. This includes the case of equal endpoints.

Each edge $e\in F$ now gives a permutation from left slot names to right slot names. Keep all its links on the blocks, including loops, with their actual positions. This gives a reversible graph $\links$ as in Section~\ref{sec:routing}. Add the remaining directed zero-weight arcs between blocks to form $\direct$. A tree link already stays inside a block.

\subsection{The obstruction}

Use \eqref{eq:H} for $\links$ with the full alphabet $F$. Write $g=|H|$, and use square brackets for images in $H$. Since $g$ divides the slot count in every reversible component, $g\mid d$. Set
\begin{equation}\label{eq:group}
 K=\langle[\wt(C)]:C\text{ a directed cycle of }\direct\rangle\le H,\qquad
 \sigma=\sum_{e\in F}[\epsilon_e]\in H,\qquad
 \bar\sigma=\sigma+K\in H/K .
\end{equation}
All these data can be computed with finite graphs and groups. For example, in each strongly connected component of $\direct$ choose directed paths from a root and let $f(x)$ be their weights in $H$. The subgroup $K$ is generated by
$f(x)+[\wt(a)]-f(y)$ over internal arcs $a:x\to y$. These differences telescope on cycles. Conversely, append the same path back from $y$ to the two paths reaching it to see that each difference belongs to $K$. For related cycle and potential criteria in labelled matroid intersection see H\"orsch et al.\ \cite[Theorems~3.9 and~3.12, Lemma~3.13]{Group}.

\begin{example}[Why the directed arcs matter]\label{ex:direct}
Take two vertices and two parallel edges. At each end the first basis is $(a,b)$ for independent vectors $a,b$. The second is $(a,b)$ on the left and $(b,a)$ on the right. With the first edge as tree, the non-tree letter interchanges the slots, so $H=\Z/2\Z$ and $K=0$. Now change just the left second basis to $(a,a+b)$. The same matching still works, but there is an ordinary arc from the first slot to the second, replacing $a$ in the first basis by $a+b$. No reverse cross-slot arc occurs. Closing by the interchange gives $K=H$. Indeed the second position on both edges works at order one.
\end{example}

\subsection{The baseline and its circulation}

Write $t=kd+\rho$ with $0\le \rho<d$. By successive perfect matchings choose a spanning $\rho$-regular subgraph $P$ of $\Gamma$, empty when $\rho=0$. The baseline $x^0$ takes $k+\1_{e\in P}$ copies of each position on $e$. At each vertex this is a union of $t$ incident bases. The desired change in the total on $e$ is
\begin{equation}\label{eq:M}
 M_e=t-x^0(B_e)=\rho-d\,\1_{e\in P},\qquad \sum_{e\ni v} M_e=0 .
\end{equation}

\begin{lemma}\label{lem:necessary}
Every feasible order $t$ satisfies $t\sigma\in K$.
\end{lemma}
\begin{proof}
Pair the $t$ baseline bases at a vertex with its $t$ target bases. Match each baseline basis to its target by ordinary exchanges, using the reversed arcs on the right. If the target counts are $x_z$, give each link the signed count $x_z-x^0_z$. These moves form a circulation. At a left copy the net inflow from local moves equals the excess sent along its link, with both signs reversed on the right. Replace non-cover exchanges by retained paths as necessary. Projection to $\direct$ gives a sum of directed closed walks of weight $\sum_{e\in F}M_e\epsilon_e$. Its image in $H$ is $t\sigma$ since $dH=0$.
\end{proof}

Conversely, for any circulation the signed edge totals sum to zero at each original vertex. If its non-tree totals agree with $M$, so do all the others. The difference is supported on the tree and vanishes by eliminating leaves. We still have to control negative position counts and rank inequalities.

\section{Closing the walk and verifying the counts}\label{sec:lift}

Assume $t\sigma\in K$. We construct a circulation with edge totals $M$. We distinguish a long walk, with direct matched exchanges, from corrections whose visits are bounded locally.

\subsection{The main walk}

Orient $|M_e|$ copies of each edge according to its sign in \eqref{eq:M}, positive from left to right. Add one oppositely oriented pair on each tree edge. The resulting directed multigraph is balanced and connected. Take an Euler tour, leaving its starting and ending visits separate. Beginning with any position on the first edge, lift each traversal to its actual link. At each internal visit, use a matched transition from the incoming to the outgoing edge basis, ordinary on the left and reversed on the right. Use the identity for equal bases. These are direct exchanges within a local component.

The two ends are at the same original vertex but may have different positions. Their blocks $s$ and $u$ lie in the same component of $\links$, since only the non-tree crossings change blocks. For the potentials $h$ from \eqref{eq:H},
\begin{equation}\label{eq:potential}
 h(u)-h(s)=\Bigl[\sum_{e\in F} M_e\epsilon_e\Bigr]=t\sigma .
\end{equation}

\subsection{Corrections with bounded visits}

Choose at most $g-1$ simple directed cycles in $\direct$ whose weights sum to $b\in\Z^F$ with $[b]=t\sigma$. Indeed, their images generate $K$ as a monoid by finiteness. In a shortest expression the partial sums including zero are distinct. Each block gets at most $g-1$ visits, and the sum of the lengths is at most $d(g-1)$.

We will append a reversible walk of weight $-b$ at $u$. It must reach potential $h(s)$, and it should avoid concentrating too many visits at one block. First work in the Cayley graph of $H$ for the signed letters $[\epsilon_e]$, retaining actual letters even when images coincide or vanish. Starting at $h(u)$, read the negatives of the signed letters of the cycles, in reverse order, omitting zero-weight local arcs. This ends at $h(s)$ by \eqref{eq:potential}. Erasing a cycle at each repeated state leaves a simple path and a list of simple cycles, possibly loops.

Translate each erased cycle independently and uniformly in $H$, keeping its signed letters. For a fixed state let $Z$ count departures there in the translated cycles. It is a sum of independent indicators with success probabilities $u_i$ given by the cycle lengths divided by $g$. Thus
\[
 \mathbb E Z\le\frac{d(g-1)}{g}\le d,\qquad
 \mathbb E\,2^Z=\prod_i(1+u_i)\le \exp(d).
\]
The probability that any state has $Z\ge4d$ is at most $g\exp(d)2^{-4d}<1$, since $g\le d$. Fix translations avoiding this event. Add both directions of a spanning tree of the Cayley graph, with opposite signed letters on the two copies of each edge. This connects the translated cycles and the simple path without changing the integral weight. An Euler trail from $h(u)$ to $h(s)$ now visits each state at most $4d+g+1$ times, allowing for the path, tree and final endpoint. A stationary trail suffices if there are no arcs.

Lift the trail from $u$ by the permutations. Each next signed letter is available at every block by bijectivity. A block has a single potential, so its visit count is bounded by that of its state. The end block $w$ is in the component of $s$ in $\links$, with $h(w)=h(s)$. It can differ from $s$ even though the potentials agree.

Apply Lemma~\ref{lem:routing} to the pair $(w,s)$. The potential equality guarantees a routing of total weight zero, allowing disconnected closed walks. This gives at most $1+5d$ further visits per block. The three corrections together have integral weight $b-b+0=0$ and cost at most
\begin{equation}\label{eq:visits}
 (g-1)+(4d+g+1)+(1+5d)\le12d
\end{equation}
visits per block. Join the trail and final routing to the main ends, keeping the separate cycles. Use the specified links and exchanges, merging adjacent endpoint visits. For each block visit fix both endpoint positions first. The simple route of Section~\ref{sec:group} inside that block meets any one local component at most once. Even two consecutive tree links require a visit between them, possibly stationary. Since each local component lies in one block, \eqref{eq:visits} bounds the correction visits to \emph{each local component}. The circulation has the desired non-tree totals, hence all the totals \eqref{eq:M}.

\subsection{From walks to bases}

Let $y_z$ be the signed count on the link of position $z$ and put $x=x^0+y$. Cut the circulation at every actual link, \emph{including tree links}. Each intervening local passage runs from one position to another. Read it forwards on the left and backwards on the right. In this ordinary orientation a passage from $a$ to $b$ gives the transfer $\mathbf e_b-\mathbf e_a$ in local position counts. By conservation these transfers sum to $y$ at the vertex. A purely local closed walk contributes zero. We only count the net transfer of a passage, without asserting that replacing $a$ by $b$ is a legal exchange.

Internal main transitions are direct exchanges. Their ordinary source edge is incoming on the left and outgoing on the right. Each edge is used this way at most $d+1$ times at a vertex, since $|M_e|\le d$ and the tree adds at most one traversal in that direction. Thus each position loses at most $d+1$ copies here. An increase on $U$ from source $B_e$ requires $|U\cap B_e|<r(U)$ by legality of this direct exchange. The total increase from such transitions is at most $(d+1)\delta(U)$ by \eqref{eq:delta}.

All other transfers, including the join of the main ends, use correction visits. An internal passage through one local component contains no link in its interior. It is one visit even if it uses many ordinary arcs, and it lies in just one of the transfers after cutting. Count it also when its entry and exit coincide. A loss at a position costs a visit to its local component, so there are at most $12d$ further losses there. For an increase on $U$ there are two cases.
\begin{itemize}
\item If $\delta(U)<d$, the transfer must visit a mixed component by Lemma~\ref{lem:rank}. Charge it to one such visit. Distinct transfers use distinct visits, so there are at most $12d\,\delta(U)$ gains.
\item If $\delta(U)\ge d$, there are at most $d$ local components at the vertex. Even charging all their visits gives at most $12d^2\le12d\,\delta(U)$ gains.
\end{itemize}
For $k\ge20d$, we therefore have $x_z\ge k-(13d+1)\ge0$. Also,
\begin{align*}
 t\,r(U)-x^0(U)
 &=\sum_{e\ni v}(k+\1_{e\in P})\bigl(r(U)-|U\cap B_e|\bigr)\ \ge\ k\delta(U),\\
 x(U)-x^0(U)&\le (13d+1)\delta(U)\ \le\ k\delta(U).
\end{align*}
This verifies every local rank inequality, including the sets with zero baseline slack, for which the correction cannot increase $x(U)$. Replace each position by its $x_z$ parallel copies. Any subset of copies has the rank of its support $U$ and size at most $x(U)\le t\,r(U)$. Edmonds' matroid partition theorem \cite[Theorem~1]{Edmonds} splits the copies into $t$ independent sets. Their total size is $dt$, so all are bases.

\begin{proof}[Conclusion of Theorem~\ref{th:main}]
For connected $\Gamma$, Lemma~\ref{lem:necessary} forces every feasible order to be a multiple of $\ord(\bar\sigma)$. We just obtained all such multiples from $20d^2$ onwards, so their gcd gives $p=\ord(\bar\sigma)$. For disconnected $\Gamma$, feasibility means membership in the intersection of the component monoids. Every feasible order is divisible by the least common multiple of their periods, and every multiple from the same threshold onwards belongs to that intersection.
\end{proof}

\section{Colour correspondences and maximal period}\label{sec:partition}

When the local matroid consists of $d$ parallel classes on a basis, call the classes colours. Each edge gives a bijection from the left colours to the right colours. In this case the local condition is simply that every colour occurs exactly $t$ times. One can group the occurrences independently, using each colour once per basis.

\begin{proof}[Proof of Theorem~\ref{th:max}]
Suppose $p=d>1$. Since $p$ is the order of $\bar\sigma$ and $|H|\mid d$, we have $|H|=d$, $K=0$ and $H$ cyclic generated by $\sigma$. Each component of $\links$ has at least $d$ slots, equally distributed among the potentials. Thus there is only one component, each block has one slot and the potentials distinguish all slots. At every vertex the local components are exactly the slot classes. A cover between two of them would give a directed arc between distinct potentials. Closing by a reversible path gives a directed cycle of nonzero image in $H$, contradicting $K=0$. Thus every ordinary exchange preserves slots.

Against a fixed incident basis the fundamental circuit of any position outside it can then contain only its matching representative and itself. It contains both since the position is not a loop. Hence each slot is one parallel class, and the independent representatives show that these classes give the partition matroid. Label the slots by their potentials in $H\simeq\Z/d\Z$. Each non-tree edge translates by the image of its letter, and the sum of translations generates $H$.

Conversely suppose we have the stated colours and translations. The aggregate sums of selected colour labels on the left and right agree, since each vertex uses every colour $t$ times and $|X|=|Y|$. The difference is $t\sum_e c_e$, so $d\mid t$. The order $d$ is feasible.

In a common matroid, parallelism propagates along the spanning tree. All positions of a given slot are parallel to the corresponding representative at the root. A non-tree identification of two different slots would make two root representatives parallel, contrary to independence. Thus all translations vanish, impossible for a generating sum when $d>1$.
\end{proof}

\subsection{The Latin-square specialization}\label{sec:latin}

Take two vertices and $d$ parallel edges. Index the edges by rows $i$ of a Latin square $L$ of order $d$. On edge $i$, left colour $j$ corresponds to right colour $L(i,j)$. The multiplicities now form a nonnegative integer array with row, column and symbol sums $t$, a $t$-multiplex in the terminology of Taranenko \cite[\S1]{Tara}. Allowing signed entries gives Pula's integer weights \cite[\S1]{Pula}.

Our quotient recovers the constant-margin case of the signed criteria of Xu \cite[Theorems~2.2--2.3 and Lemma~3.1]{Xu} and Ivers \cite[Lemma~1 and Theorems~1--2]{Ivers}. Relabel using one row and column so the square is a loop table $i*j$ with identity $0$. Take row $0$ as tree. The blocks are individual colours, $\links$ is connected since $i*0=i$, and $K=0$. With $h(0)=0$ the potentials satisfy
\[
 h(i*j)-h(j)=[\epsilon_i]=h(i),
\]
where the tree letter is interpreted as zero. Thus the universal abelian group on generators $q(i)$ with $q(i*j)=q(i)+q(j)$ maps onto $H$. Conversely assigning $q(i)$ to letter $i$ telescopes along every closed walk, giving the inverse. Hence $\sigma$ corresponds to $\sum_i q(i)$, of order at most two by equal fibre sizes and inverse pairing. A signed array of order $t$ becomes nonnegative on adding a sufficiently large constant array of order $kd$. Thus $t=(t+kd)-kd\in S-S$. Conversely, differences of feasible arrays realize every signed order in $S-S$. The signed orders are exactly $p\Z$, equivalently the integers with $t\sigma=0$.

\subsection{A single exceptional edge}

The following extends the exceptional shift used by Bernshteyn and Kostochka \cite[Theorem~1.11 and \S3]{Bern} for an order-one obstruction. On any $\Gamma$ take identity colour correspondences except on one edge, where the permutation has cycle lengths $a_1,\ldots,a_s$. Then
\begin{equation}\label{eq:shift}
 S=\langle a_1,\ldots,a_s\rangle .
\end{equation}
Indeed the left and right colour totals agree, so the multiplicities on the exceptional edge are invariant under its permutation. Conversely a proper $d$-edge-colouring exists by bipartite factorization. Relabel it $a_i$ times, once for each possible exceptional-edge colour on the chosen cycle. The exceptional multiset is invariant, so the aggregate counts are correct at both ends. This proves \eqref{eq:shift} by addition.

A single $d$-cycle gives period $d$. Two cycles of lengths $a,a+1$ for $a\ge2$ give period one at degree $2a+1$. The least element of $\langle a,a+1\rangle$ in residue $j$ modulo $a$ is $j(a+1)$ for $0\le j<a$. Thus the largest missing order is $(a-1)(a+1)-a$, and the \emph{conductor}, the least order from which all orders occur, is $a(a-1)$.

\section{Graphic squares and the quadratic lower bound}\label{sec:graphic}

We implement the exceptional permutation with four spanning forests in a single graphic matroid. The wheel, the four tree types and the aggregate rank count come from Harvey \cite[\S3, Theorem~8, (6) and Claims~9--10]{Harvey}, with rows and columns interchanged here. Jung \cite[Theorem~3(1)]{Jung} states a related necessary divisibility $m\mid rc$ for a rank-$2m$ wheel with an $r\times c$ distinguished block at order one. We give the count for arbitrary replication at a single corner, then put several wheels at that same corner. This common cell couples their orders additively, whereas disconnected instances intersect their order sets.

\subsection{The four cell bases}

Fix $a_1,\ldots,a_s$ as in Theorem~\ref{th:examples}, and set $n=2\sum_i a_i$. Take the direct sum of graphic matroids of ranks $2a_i$. A cell basis is the union of its bases in the summands. In every summand use the last row and last column as the distinguished lines.

For a summand with $a=a_i\ge2$, take a hub $o$ and alternating rim vertices $u_j,v_j$, $j\in\Z/a\Z$, in cyclic order $u_j,v_j,u_{j+1},\dots$. At a cell take the $a$ spokes of type $A$ and the $a$ matching edges of type $B$ given by
\begin{equation}\label{eq:wheel}
 A_j=\begin{cases}ou_j&\text{ordinary row},\\ ov_j&\text{last row},\end{cases}
 \qquad
 B_j=\begin{cases}v_ju_j&\text{ordinary column},\\ v_ju_{j+1}&\text{last column}.\end{cases}
\end{equation}
Every matching pair has exactly one spoke, so each choice is a tree. For $a=1$ use two coloops, one of each type. Only the two line indicators matter across all summands, giving at most four distinct bases.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
 lab/.style={font=\small,inner sep=0pt},spoke/.style={aqua,line width=1.6pt},
 rim/.style={rust,line width=1.1pt},vertex/.style={circle,fill=ink,inner sep=1.8pt}]
\foreach \k/\dx/\heading in {0/0/Ordinary column,1/5.2/Last column}{
 \begin{scope}[shift={(\dx,0)}]
 \node[font=\small\bfseries,text=ink] at (0,2.05) {\heading};
 \foreach \i in {0,1,2}{
  \coordinate (u\i) at ({150-120*\i}:1.36);
  \coordinate (v\i) at ({90-120*\i}:1.36);
  \node[lab] at ({150-120*\i}:1.68) {$u_{\i}$};
  \node[lab] at ({90-120*\i}:1.68) {$v_{\i}$};
 }
 \foreach \i in {0,1,2}{
  \pgfmathtruncatemacro{\j}{mod(\i+\k,3)}
  \pgfmathtruncatemacro{\l}{mod(\i+1-\k,3)}
  \draw[black!40,thin,densely dotted] (v\i)--(u\l);
  \draw[rim] (v\i)--(u\j);
  \draw[spoke] (0,0)--(v\i);
 }
 \node[vertex] at (0,0) {};
 \node[lab] at (0,-.25) {$o$};
 \foreach \i in {0,1,2}{
   \node[vertex] at (u\i) {};
   \node[vertex] at (v\i) {};
 }
 \end{scope}
}
\node[text=ink,font=\small\bfseries] at (10.4,2.05) {Corner indices};
\node at (10.4,.37) {\small\begin{tabular}{@{}lcc@{}}
\toprule
Edge & Row & Column\\
\midrule
\textcolor{aqua}{$A_j$} & $j$ & $j+1$\\
\textcolor{rust}{$B_j$} & $j+1$ & $j$\\
\bottomrule
\end{tabular}};
\draw[spoke] (8.85,-.7)--(9.45,-.7) node[right=3pt,lab,text=black] {Spokes $A$};
\draw[rim] (8.85,-1.17)--(9.45,-1.17) node[right=3pt,lab,text=black] {Matching $B$};
\end{tikzpicture}
\caption{Two trees in the last row for $a=3$. Thick spokes are fixed. Dotted rim edges are unselected. Each rim edge $B_j$ starts at $v_j$ and reaches $u_j$ or $u_{j+1}$. At the corner, contracting the spokes sends $B_j$ to the surviving $u_{j+1}$, while contracting the matching puts the end of $A_j$ in the pair indexed by $u_{j+1}$. The table gives both line labels at the corner.}\label{fig:wheel}
\end{figure}

\subsection{Saturation and the corner}

At order $t$ a row contains at most $at$ type-$A$ entries in this summand, since the spokes there have rank $a$. A column similarly contains at most $at$ type-$B$ entries. Together the bounds sum to $2ant$, exactly the total contribution of this summand, since every basis of a direct sum restricts to a basis in each summand. Every bound is tight. Each basis in each row partition therefore uses every fixed spoke once, and each column basis uses every fixed matching edge once.

In a row, contract the fixed spokes. The remaining matching edges are labelled by their surviving rim endpoint. In a column, contract the fixed matching. Label the resulting spoke ends by the $u$-index of the pair they reach. In both cases a basis uses each surviving label once. Concretely, use labels $(A,j),(B,j)$ within this summand. The first part of each line basis has its original indices, $A_j$ on rows and $B_j$ on columns. For the other part the label is also $j$ except at $(n,n)$, where the row index of $B_j$ and the column index of $A_j$ both become $j+1$ by \eqref{eq:wheel} and Figure~\ref{fig:wheel}. The same description holds for $a=1$ with trivial shifts. Conversely, one of every label on a line lifts to a basis, since it supplies a basis of the fixed part and a basis after contraction.

We have proved that feasibility with the given cell totals is equivalent to $t$ occurrences of each local label on every line. Indeed, one may distribute the $t$ copies of each label bijectively among $t$ bases on that line. Compare the row and column totals of each label over the whole square. All cells but the corner cancel. For each type in each summand the corner multiplicities must therefore be constant around the cycle $j\mapsto j+1$. The total on the corner is $t$, proving $t\in\langle a_1,\ldots,a_s\rangle$.

Conversely fix $t=a_i$. At the corner take each label of one type in summand $i$ once. To complete the square, use $t$ Latin squares on the $n$ labels, now including summand names. Relabel the symbols of the cyclic square separately in each copy to prescribe its corner label. In each cell take the indicated positions using their original indices. The corner multiset is invariant under its shift, so every row and column has all the required counts. The line criterion gives feasibility. Addition yields the claimed monoid.

Every nonzero additive submonoid of $\NN$ is generated by its least positive member and the least representatives of the attained residues modulo it. In particular $a,a+1$ give rank $4a+2$, first positive order $a$ and conductor $a(a-1)$ by the calculation after \eqref{eq:shift}. This proves the graphic assertions of Theorem~\ref{th:examples}.

\section{All proper divisors at a fixed rank}\label{sec:flags}

Let $m$ be a proper divisor of $n$, and write $n=hm$ with $h\ge2$. If $h$ is even, $h/2$ equal graphic summands already give $S=m\NN$. We give a construction for all $h$ over $\mathbb C$ using two opposite orders on $h$ grades of size $m$.

\subsection{The required flags}

Give each row a flag whose successive subquotients are the grades $1,\ldots,h$ in order, and each column a flag with grades $h,\ldots,1$ in reverse order. Give each successive quotient $m$ coordinate axes. Require each cell to have $m$ vectors in each grade, adapted to both flags. Thus each grade-$i$ vector lies in the corresponding step of each flag and maps to a nonzero multiple of one axis in each grade-$i$ quotient. The $m$ vectors use every such axis once. Require row and column indices to agree except at the last corner, where the column-to-row map in each grade is a full $m$-cycle.

To see why this suffices, fix $1\le k<h$. Each row uses at most $kmt$ vectors of grades $1,\ldots,k$, and each column at most $(h-k)mt$ of the complementary grades, by rank. Summed over lines the bounds total $n^2t$, forcing equality on each line and in each individual basis. Doing this for every $k$ forces every basis to use each successive quotient axis once. Conversely any such choice is a basis by successive lifting. Hence the line criterion is again $t$ occurrences of each local label. Aggregating over the square forces constant corner multiplicities within each grade, giving $m\mid t$.

At $t=m$, in cell $(i,j)$ take all $m$ vectors of grade $1+((i+j)\bmod h)$. Each line uses every grade exactly $m$ times, hence every local label exactly $m$ times. Thus $S=m\NN$.

\subsection{Realizing the corner twist}

Choose invertible $m\times m$ matrices $D_1,\ldots,D_h$ with $D_1\cdots D_h=I$, each similar to a weighted full cyclic shift, meaning a monomial matrix with a single cycle. For even $h$ use pairs $P,P^{-1}$ for the ordinary cyclic shift $P$. For odd $h$ start with
\[
 P,\quad W,\quad (PW)^{-1},
\]
then use pairs. Here $W$ is diagonal with the $m$th roots of unity, each once. It is similar to $P$ by distinct eigenvalues, and $(PW)^{-1}$ is a weighted reverse shift. This choice also works for even $m$, when an odd number of ordinary full cycles cannot have identity product by sign.

Let $L$ be lower block unit bidiagonal with subdiagonal blocks $I$ and $U$ upper block unit bidiagonal with superdiagonal blocks $X_i$. Set
\[
 T_1=I,\qquad X_i=D_i-T_i,\qquad T_{i+1}=D_i^{-1}T_i\quad (i<h).
\]
With $X_h=0$, we have $T_h=(D_1\cdots D_{h-1})^{-1}=D_h$. Block elimination gives
\begin{equation}\label{eq:factor}
 UL=L'\,\diag(D_1,\ldots,D_h)\,U'
\end{equation}
with $L'$ lower and $U'$ upper block unitriangular. Indeed $UL$ has diagonal $I+X_i$ and adjacent off-diagonals $I$ below and $X_i$ above. The first pivot is $I+X_1=D_1$, and the subsequent pivots are
\[
 I+X_i-D_{i-1}^{-1}X_{i-1}=T_i+X_i=D_i .
\]
Conjugate the entire identity \eqref{eq:factor} by one block diagonal matrix, choosing its diagonal blocks separately to make every $D_i$ a weighted full cycle. All four triangular factors retain identity diagonal blocks. The product condition was needed only before conjugation and need no longer hold.

The following array specifies the cell bases by their columns.
\[
 \begin{array}{c|cc}
 &\text{ordinary column}&\text{last column}\\ \hline
 \text{ordinary row}& I & U\\
 \text{last row}&L' & UL
 \end{array}
\]
Ordinary rows use the standard prefix flag, the last row its $L'$ image. Ordinary columns use the standard suffix flag, the last column its $U$ image. Use the transported axes in each case. Away from the corner, triangularity gives identity maps on all the required grade quotients. At the corner, coordinates in the last row are $(L')^{-1}UL=\diag(D_i)U'$, while in the last column they are $U^{-1}UL=L$. These give exactly the required cycles and identities. This finishes Theorem~\ref{th:examples}.

Connectedness in Theorem~\ref{th:max} is essential. Combine two rank-six squares of periods two and three as disconnected components, with both configurations placed in the same complex space of dimension six. The combined vector matroid restricts correctly and the period is six.

\section{Prescribing the group and its element}\label{sec:pair}

The period records only the order of the element in \eqref{eq:group}. A variation of the two matchings in Section~\ref{sec:graphic} gives control of the entire pair.

\begin{proposition}\label{prop:pair}
For any finite abelian group $G$ and $s\in G$ there is a common square of rank $n=2|G|$, representable over every field, for which the construction with the first row and first column as tree gives
\[
 (H/K,\bar\sigma)\simeq(G,s),\qquad S=\ord(s)\NN .
\]
\end{proposition}

\begin{proof}
Put $m=|G|$ and choose $g_1,\dots,g_n\in G$ generating $G$, with $g_1=0$ and $\sum_j g_j=s$. List all elements starting with zero, add a balancing element and pad with zeros. Use a hub $o$ and vertices $u_k,v_k$ indexed by $k\in G$. In cell $(i,j)$ take the spokes $A_k=ou_k$ for $i<n$ or $A_k=ov_k$ for $i=n$, and the matching edges $B_k=v_k u_{k+g_j}$. Each cell is a tree. Equivalently, in the reduced incidence representation take independent vertex vectors $u_k=x_k$, $v_k=x_k+y_k$ with $x_k,y_k$ the standard coordinate vectors. The spokes then have columns $x_k$ or $x_k+y_k$ and the matching columns $x_k+y_k-x_{k+g_j}$.

By the same rank count and contractions as in Section~\ref{sec:graphic}, each line requires $t$ occurrences of each of the $2m$ type-index labels, and these counts suffice. In an ordinary row, both ends give the same index to each position. In the last row, a crossing to column $j$ takes
\[
 (A,k)\longmapsto(A,k+g_j),\qquad
 (B,k+g_j)\longmapsto(B,k).
\]

We verify that these labels are precisely the local components. In a row the fixed part is the spokes. No exchange can replace a matching edge by another spoke since the fixed part is already saturated. In a column the roles reverse. Within the fixed part only equal indices exchange, as the other indices are already present. Within the second part the same holds after contraction. Conversely equal local labels exchange in both directions by the lifting criterion. Thus, after reversal on the right, all cross-type arcs go from $A$ to $B$. Tree links identify identical labels. The blocks are the individual labels, each type is a reversible component since the $g_j$ generate $G$, and no directed cycle changes type. Hence $K=0$.

Give $(A,k)$ potential $k$ and $(B,k)$ potential $-k$ in $G$. The left-to-right change is $g_j$ on the last row and zero elsewhere, independent of the type. These changes telescope around closed walks, giving a surjection $H\to G$ taking $\sigma$ to $s$. Since $|H|$ divides the $m$ slots of either reversible component, this is an isomorphism.

It remains to realize every $t>0$ with $ts=0$. We use Marshall Hall Jr.'s theorem on differences of bijections \cite{Hall}, stated also in \cite[\S1]{Aliabadi}. A sequence of length $|D|$ in a finite abelian group $D$ is the termwise difference of two enumerations of $D$ if its sum is zero. Apply this with
\[
 D=G\times\Z/(2t)\Z,\qquad
 \text{$t$ copies of $(g_j,0)$ for each $1\le j\le n$}.
\]
The sequence has length $2mt$ and sum zero. Read each pair of enumerated elements as column potential minus last-row potential in the first coordinate. The second coordinates agree. Assign $t$ second-coordinate values to type $A$ and the others to type $B$. Each pair now specifies a unique position in its last-row cell because the potential change on either type is $g_j$. Every last-row label is used $t$ times. Over the columns collectively, every type and column potential also occurs $t$ times, so no individual column has exceeded its quota.

Make a bipartite multigraph between the $n$ columns and the $n$ type-potential pairs, with multiplicities the remaining column quotas. Each vertex has degree $(n-1)t$. Factor into perfect matchings and give $t$ matchings to each ordinary row. Potentials agree across all ordinary-row cells, so the matchings complete every line and put $t$ selections in every cell. Necessity follows from Lemma~\ref{lem:necessary}, proving the assertion.
\end{proof}

\section*{Contributions}
Mark Gladden directed the research at EQP AI, selected the problems and oversaw the work. AI systems contributed substantially to mathematical derivations, literature analysis, criticism of the arguments, figures and manuscript preparation. The results are presented with written proofs.

\begingroup
\raggedright
\bibliographystyle{unsrtnat}
\bibliography{paper}
\endgroup
\end{document}